\documentclass[11pt]{article}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=1in]{geometry}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}
\newcommand{\Z}{\mathbf Z}
\newcommand{\F}{\mathbf F}
\newcommand{\rank}{\operatorname{rank}}
\newcommand{\mh}{\mathfrak M_H(G)}
\title{Detecting finite generation from one sequence of class groups}
\author{requirebuzz}
\date{}

\begin{document}
\maketitle
\begin{abstract}
For a finitely ramified compact \(p\)-adic Lie extension containing the cyclotomic
\(\Z_p\)-extension, we characterize finite generation of the unramified Iwasawa
module modulo its \(p\)-primary torsion over the Iwasawa algebra of the cyclotomic
kernel. The test uses one ordinary ideal class group at each stage. It counts
cyclic \(p\)-power factors longer than a variable threshold, which can be chosen
without knowing the exponent of the \(p\)-primary torsion upstairs.
The normalized count has an integer or infinite limit.
\end{abstract}

\section{Module setup and uniform recovery}
Let \(G\) be a compact \(p\)-adic Lie group and \(H\triangleleft G\) a closed
subgroup with \(G/H\simeq\Z_p\). Put \(\Lambda(G)=\Z_p[[G]]\). Fix a
\(G\)-normal uniform open subgroup \(J\) of \(H\). Such a subgroup is obtained by
choosing a sufficiently small open Lie lattice invariant under the compact
group \(G\). Choose a procyclic lift \(\Gamma_0\simeq\Z_p\) of an open subgroup
of \(G/H\), small enough to act trivially on \(J/J^p\); a procyclic lift
exists by lifting a generator inside an open pro-\(p\) subgroup. Set
\(G_0=J\rtimes\Gamma_0\), \(J_n=J^{p^n}\),
\[
 I=(p,J-1)\subset\Lambda(G_0),\qquad
 \mathfrak a_n=(J_n-1),\qquad
 M_n=M/\mathfrak a_nM,\quad P_e=p^eM.
\]
The augmentation-related ideals and all module operations are closed.
Let \(D=\Z_p[[\Gamma_0]]_{(p)}\), a discrete valuation ring, and
\(R_0=\F_p[[\Gamma_0]]\). Tensor products with \(D\) refer to restriction
to the indicated coefficient subring, not to a central localization of
\(\Lambda(G)\). Write \(L=M/M(p)\) for the quotient by the \(p\)-primary
torsion. The condition \(M\in\mh\) means that \(L\) is finitely generated
over \(\Lambda(H)\).

\begin{theorem}[Uniform recovery]\label{thm:rec}
For every finitely generated \(\Lambda(G)\)-module \(M\) there is \(c\) such
that, if \(0\le e\le n-c\) and \(k=p^{n-e}\), the canonical map induces
\[
 \frac{P_e}{pP_e+I^kP_e}\ \simeq\
 \frac{p^eM_n}{p^{e+1}M_n+I^kp^eM_n}.
 \tag{1}
\]
In the Smith data of \(D\otimes M_n\), count free factors as factors of
infinite exponent. Its largest exponent is bounded in \(n\) precisely when
\(M\in\mh\), and in that case it eventually equals
\(\min\{e:p^eM\text{ is finitely generated over }\Lambda(H)\}\).
Use largest exponent zero for the zero module. Otherwise that exponent is
at least \(n-O_M(1)\). Moreover, for \(e\) at least the exponent killing
\(M(p)\) and \(n-e\ge c\), the number of exponents exceeding \(e\) is
\(\gg_M p^{\delta(n-e)}\), where \(\delta\) is the degree of the nonzero
eventual polynomial
\[
 d(k)=\rank_{R_0}\bigl(L/(pL+I^kL)\bigr).
 \tag{2}
\]
\end{theorem}
\begin{proof}
The graded algebra for \(I\) is Noetherian on both sides. Its degree zero
part is \(R_0\), commuting with the degree-one generators (the symbol of
\(p\) and those from uniform generators of \(J\)) by the action assumption.
For \(p=2\) the degree-one symbols commute by \([J,J]\subset J^4\).
For odd \(p\), \([J,J]\subset J^p\) and
\((1+x)^p-1\equiv px\pmod{I^3}\) show that their commutator is a linear
combination of the products of the symbol of \(p\) and a group
generator's symbol. Filtering each graded piece further by the number
of group symbols gives a commutative polynomial quotient over \(R_0\).
The leading-term argument then gives Noetherianity for the first graded
algebra. In particular, for a fixed inclusion \(P\subset V\) of finitely
generated modules, the induced graded module of \(P\) in \(V\) is finitely
generated. Lifting homogeneous generators and successively subtracting
their terms gives
\[
 P\cap I^sV\subset I^{s-C}P\quad(s\ge C).
 \tag{3}
\]
The limiting subtraction is valid because \(I^s\) tends to zero in the
profinite topology and the finitely generated submodules are closed.

By Noetherianity \(p^tM(p)=0\) for some \(t\).
Multiplication by \(p\) identifies \((P_i,P_{i+1})\) with
\((P_{i+1},P_{i+2})\) for \(i\ge t\). Thus (3) gives a single \(C\) with
\[
 P_{i+1}\cap I^sP_i \subset I^{s-C}P_{i+1}\quad(s\ge C,\ i\ge0).
 \tag{4}
\]
For \(0\le i\le n\) write \(k_i=p^{n-i}\) and
\(E_i=\sum_{j=i}^n I^{k_j}P_j\).
Binomial expansion for \(g^{p^n}-1\), \(g\in J\), using
\(v_p\binom{p^n}{\ell}\ge n-v_p(\ell)\), gives
\(\mathfrak a_nM\subset E_0\).
If \(i<e\le n-c\), choose \(c\) so \(k_i-C\ge k_{i+1}\).
Since \(E_{i+1}\subset P_{i+1}\), (4) then gives
\[
 E_i\cap P_{i+1}\subset E_{i+1}.
 \tag{5}
\]
Consequently \(P_e\cap\mathfrak a_nM\subset E_e\subset
I^{k_e}P_e+P_{e+1}\), proving (1).
The number of Smith exponents exceeding \(e\) is the generic \(R_0\)-rank
of \(p^eM_n/p^{e+1}M_n\), so (1) gives the lower bound
\(d_e(k)=\rank_{R_0}(P_e/(P_{e+1}+I^kP_e))\).
Here \(d_e(1)=0\) precisely when \(P_e\) is finite over \(\Lambda(H)\):
the quotient at \(k=1\) is finite over \(R_0\), so rank zero means it is
finite over \(\F_p\), and compact Nakayama applies over \(\Lambda(J)\).
Conversely, when \(P_e\) is finite over \(\Lambda(H)\), its \(J_n\)-coinvariants
are finite over \(\Z_p\), so their localization at \((p)\) in
\(\Z_p[[\Gamma_0]]\) vanishes. This implies the upper bound \(e\) for all
largest exponents. Since \(L\simeq P_t\), choosing \(e\) just below the
least valid threshold, or choosing \(e=n-c\) when there is none, proves
the assertions about the largest exponents. For \(e\ge t\), \(d_e=d\).
Modulo \(p\) the graded algebra is a quotient of
\(R_0[Y_1,\ldots,Y_{\dim H}]\); after passing to the fraction field of
\(R_0\), Hilbert--Serre gives the asserted cumulative polynomial. Its
degree lies between \(0\) and \(\dim H\), and its leading coefficient is
positive whenever \(d(1)>0\).
\end{proof}

For example, take \(H=J=\langle h\rangle\simeq\Z_p\) in
\(G=H\times\Gamma_0\), and \(M=\Lambda(G)/(h-(1+p^s))\) with \(s\ge2\).
The unique Smith exponent of \(D\otimes M_n\) is \(n+s\) by binomial
valuation (valid also at \(2\)). This shows that slope one in the
general lower bound cannot be improved; adding \(a\) freely acting
\(\Z_p\) variables to \(H\) repeats that exponent \(p^{an}\) times.

\section{One sequence of ordinary class groups}
Let \(\mathcal F/K\) be a finitely ramified compact \(p\)-adic Lie extension
of number fields containing the cyclotomic \(\Z_p\)-extension. Let \(H\)
be its cyclotomic kernel. In this section \(X\) denotes the Galois group
over \(\mathcal F\) of its maximal abelian pro-\(p\) extension unramified
at all finite places (including those over \(p\)) and split at its real
places. Define
\[
 d_H=\dim H,\qquad U_{n,m}=J_n\rtimes\Gamma_0^{p^m},\quad
 A_{n,m}=\mathrm{Cl}(\mathcal F^{U_{n,m}})[p^\infty],
 \qquad r_e(A)=\dim_{\F_p}(p^eA/p^{e+1}A).
\]
The class group here is the ordinary, not narrow, ideal class group.

\begin{theorem}[Single-sequence test]\label{thm:class}
Suppose \(d_H\ge1\). With \(d_e(k)\) defined as in the proof of
Theorem~\ref{thm:rec} for \(M=X\), the following bounds hold uniformly
for \(m\ge0\) and \(0\le e\le n-c\):
\[
 \begin{aligned}
 p^m d_e(p^{n-e})-O(p^{d_Hn})
 &\le r_e(A_{n,m})\\
 &\le p^m d_e(1+d_H(p^n-1))+O(p^{d_Hn}).
 \end{aligned}
 \tag{6}
\]
If \(e_n\to\infty\), \(n-e_n\to\infty\), and \(m(n)-d_H n\to\infty\),
then
\[
 \lim_{n\to\infty}p^{-m(n)}r_{e_n}(A_{n,m(n)})
 =\sup_{k\ge1}d(k)\in\Z_{\ge0}\cup\{+\infty\}.
 \tag{7}
\]
The limit is zero exactly when \(X\in\mh\).
If that limit is positive and \(e_n=o(n)\), then
\[
 \lim_{n\to\infty}\frac{\log_p r_{e_n}(A_{n,m(n)})-m(n)}{n}=\delta
 \tag{8}
\]
for the degree in (2). One may take \(e_n=\lfloor\sqrt n\rfloor\) and
\(m(n)=(d_H+1)n\). This is a limit criterion, not a finite stopping test.
\end{theorem}
\begin{proof}
Let \(\mathcal M\) be the extension defining \(X\), and put
\(P_U=\operatorname{Gal}(\mathcal M/\mathcal F^U)\).
For \(U=U_{n,m}\) the homological five-term sequence gives
\(H_2(U,\Z_p)\to X_U\to P_U^{\rm ab}\to U^{\rm ab}\to0\).
The numbers of generators of \(H_2(U,\Z_p)\) and \(U^{\rm ab}\) are
bounded independently of \(n,m\): a uniform group of dimension \(d_H\)
has mod \(p\) cohomology the exterior algebra on \(d_H\) generators,
and Hochschild--Serre for the procyclic quotient bounds the degrees
one and two uniformly (universal coefficients give the homology bound).
The ordinary class group quotient of \(P_U^{\rm ab}\) is obtained by
killing all finite and real inertia, since the relevant finite-layer
class extension embeds in \(\mathcal M\) after base change to \(\mathcal F\).
Inertia injects into \(U\); real inertia is trivial because \(U\)
is torsion free. Each finite inertia subgroup has uniformly bounded
generator number, as do closed subgroups of the fixed uniform group
\(J\) and the procyclic quotient. Only finitely many base primes can
ramify. They have uniformly bounded splitting in the cyclotomic
tower \(\mathcal F^{U_{0,m}}/\mathcal F^{U_{0,0}}\) because their local
cyclotomic decomposition groups are open. Thus there are
\(O(p^{d_Hn})\) inertia contributions at level \(n,m\).
It follows that the kernel and cokernel of \(X_U\to A_{n,m}\) have
\(\Z_p\)-generator numbers \(O(p^{d_Hn})\). In particular \(X_{G_0}\)
is finitely generated over \(\Z_p\), so compact Nakayama makes \(X\)
finitely generated over \(\Lambda(G)\).
Adding a relation subtracts at most one from each \(r_e\) by intersecting
its cyclic kernel with \(p^e\) times the source. A general kernel costs
at most its generator number. For an inclusion with \(s\)-generated
cokernel, Smith form bounds each layer of the smaller module above by
the corresponding layer of the larger; mapping a direct sum with \(s\)
cyclic free modules onto the larger gives the reverse bound with error
\(s\). Consequently
\[
 |r_e(X_U)-r_e(A_{n,m})|=O(p^{d_Hn})
 \tag{9}
\]
uniformly also in \(e\).

Write \(Z_i=P_i/P_{i+1}\) for \(P_i=p^iX\). As in the previous proof,
\(\operatorname{gr}_I Z_i\) is finite over a polynomial ring in
\(d_H\) variables over \(R_0\). Its \(R_0\)-torsion is a finite graded
submodule and is annihilated by a fixed power of \(\gamma_0-1\).
Taking associated graded pieces of the torsion in \(Z_i/I^kZ_i\)
therefore bounds its \(\F_p\)-dimension by \(O(k^{d_H})\).
The constant is uniform in \(i\), since \(Z_i\) and its filtration
stabilize up to isomorphism beyond the \(p\)-primary torsion exponent:
\[
 \dim_{\F_p}(Z_i/I^kZ_i)_{\rm tors}\ll k^{d_H}.
 \tag{10}
\]
Put \(\omega_m=\gamma_0^{p^m}-1\).
In characteristic \(p\), the \(J/J_n\) augmentation ideal dies at
power \(1+d_H(p^n-1)\). Indeed, its nilpotent graded algebra is
generated by commuting symbols whose \(p^n\)-th powers vanish.
Thus, for this \(k\), \((Z_e/I^kZ_e)/\omega_m\) surjects onto the
\(e\)-th layer of \(X_U\), giving the upper bound by (10), since
\(\omega_m=(\gamma_0-1)^{p^m}\) over \(R_0\).

For the lower bound keep \(E_i,k_i\) and (5) from the previous proof
and set \(B_i=P_e\cap(\omega_mP_i+E_i+P_{e+1})\).
The \(e\)-th layer of \(X_U\) surjects onto \(P_e/B_0\).
The final quotient \(P_e/B_e\) has dimension at least
\(p^m d_e(k_e)\). To bound what is lost, write \(y\in B_i\) as
\(\omega_m x+u\) with \(x\in P_i,\ u\in E_i+P_{e+1}\).
For \(i<e\), the class of \(x\) in \(Z_i/I^{k_i}Z_i\) is killed by
\(\omega_m\). If this class vanishes, remove the \(I^{k_i}P_i\)
part of \(x\) from the expression and use (5) on the remaining
error; then \(y\in B_{i+1}\). The same argument for a difference
makes the map from allowable classes of \(x\) onto \(B_i/B_{i+1}\)
well defined. Thus the difference has dimension at most
\(\dim_{\F_p}(Z_i/I^{k_i}Z_i)[\omega_m]\), bounded by \(O(k_i^{d_H})\)
by (10). Since \(d_H\ge1\), the sum of these bounds is
\(O(\sum_{i<e}p^{d_H(n-i)})=O(p^{d_H n})\).
Equation (9) now gives (6). Divide by \(p^m\) and let both depth
arguments tend to infinity, using \(P_{e_n}\simeq L\) eventually,
to obtain (7). The Hilbert polynomial from Theorem~\ref{thm:rec}
then gives (8).
\end{proof}

\section*{Scope and related results}
Perbet's diagonal-layer estimates \cite{perbet} address mod-\(p\)
rank and the size of a truncated quotient; his proof of
Corollary 2.4 already uses stabilization of the high \(p\)-layers.
The uniform cross-layer lifting (4)--(5) controls their simultaneous
depth, and (6) uses a separately faster cyclotomic direction and the
number of factors above a moving threshold. Standard Ore-localization
terminology is as in \cite{cfksv}. Earlier one-sequence tests for
pseudo-nullity address a different module property. Neither (7) nor
(8) assumes commutativity of the cyclotomic kernel. No assertion is
made that a particular tower satisfies the finite-generation property,
and no special-value or main-conjecture input is used.

\noindent AI tools used: ChatGPT
\end{document}